\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{enumitem,booktabs,array,microtype,needspace}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Near-quadratic counterexamples and equality thresholds in graph supersaturation},pdfauthor={Liping Zhang, Qinghai Liu, Menghan Ma, Yanmei Hong},pdfsubject={Graph supersaturation and exact extremal structure},pdfkeywords={supersaturation, graph join, star forest, stability}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem*{citedtheorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\ex}{ex}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Aut}{Aut}
\newcommand{\HH}{\mathcal H^*}

\setlist[enumerate]{itemsep=4pt,topsep=5pt}
\title{Near-quadratic counterexamples and equality thresholds in graph supersaturation}
\author{Liping Zhang, Qinghai Liu, Menghan Ma, Yanmei Hong}
\date{}
\begin{document}
	\vspace*{1em}
	\begin{center}
		{\LARGE Near-quadratic counterexamples and
			equality thresholds\\ in graph supersaturation 	\footnote{ 
				 E-mail addresses: lzhang@fzu.edu.cn (L.~Zhang), qliu@fzu.edu.cn (Q.~Liu),
				menghanma664@163.com (M.~Ma), yhong@fzu.edu.cn (Y.~Hong).}}
		\vspace{1em}
	\\
		{\large Liping Zhang\textsuperscript{a},
			Qinghai Liu\footnote{ Corresponding author.}\textsuperscript{a,c,*},
			Menghan Ma\textsuperscript{a},
			Yanmei Hong\textsuperscript{b,c}\par}
		\vspace{0.5em}
		{\small\itshape
			\textsuperscript{a}Center for Discrete Mathematics, Fuzhou University, Fuzhou, Fujian, 350108 China\par
			\textsuperscript{b}School of Mathematics and Statistics, Fuzhou University, Fuzhou, Fujian, 350108 China\par
			\textsuperscript{c}Key Laboratory for Operations Research and Cybernetics of Fujian Universities\par}
	\end{center}

	\begin{abstract}
		Let $h_F(n,q)$ be the minimum number of copies of $F$ in an
		$n$-vertex graph with $\ex(n,F)+q$ edges. Let $t_F(n,q)$ be the corresponding minimum over graphs
		obtained by adding $q$ edges to an extremal $F$-free graph.
		For $\chi(F)=d+1\ge3$, let $\mu_d(F)$ be the minimum graphic rank
		of an induced subgraph whose deletion leaves a $(d-1)$-colorable
		graph. 
		If $\ex(n,F)=t_d(n)+O_F(n)$, we prove
		$h_F(n,q)\le C_F n^{v(F)-\mu_d(F)}(1+q/n)^{\mu_d(F)}$
		for $1\le q\le\eta_F n^2$, with constants $C_F,\eta_F>0$.
		We compute $\mu_d(F)$ for a class
		of star-forest joins. For every $d\ge2$ and $0<\varepsilon<1$,
		we construct a fixed connected stable graph $F$ with
		$\chi(F)=d+1$ such that $h_F(n,q)=o(t_F(n,1))$ uniformly for
		$1\le q\le n^{2-\varepsilon}$. These examples give a quantitative strengthening of the known
		counterexamples to Mubayi's supersaturation conjecture for general
		graphs. Suppose the unique extremal graph is
		$K_{a-1}\vee T_d(n-a+1)$, where $a\ge2$. An unbounded
		initial interval of equality $h_F(n,q)=t_F(n,q)$ then
		requires $\mu_d(F)=a$. At this boundary, the equality threshold
		can have different orders. These results extend the study of
		Ma and Yuan from color-$k$-critical graphs to graphs with this
		extremal structure.
		
	\end{abstract}
	\noindent\textbf{Keywords:} supersaturation; counterexamples; star forest; thresholds;
	extremal graph; stability.
	\par\noindent\textbf{Mathematics Subject Classification (2020):} 05C35.
	\section{Introduction}
	
	Adding edges to an extremal $F$-free graph gives a natural
	construction for the supersaturation problem. We compare
	its number of copies of $F$ with the unrestricted minimum.
	We also study how the range of equality depends on the
	forbidden graph.

	Let $F$ be a fixed graph on $f$ vertices. Write $\ex(n,F)$ for
	the maximum number of edges in an $n$-vertex $F$-free graph.
	Let $h_F(n,q)$ be the minimum number of copies of $F$ in an
	$n$-vertex graph with $\ex(n,F)+q$ edges. Let $t_F(n,q)$ be
	the corresponding minimum over graphs obtained by adding
	$q$ edges to an extremal $F$-free graph, and let
	$c(n,F)=t_F(n,1)$. Copies need not be induced. We write
	$N_F(G)$ for the number of injective edge-preserving maps
	from $F$ to $G$, divided by $|\Aut(F)|$, where $\Aut(F)$
	is the automorphism group of $F$. The surplus $q$ is an
	integer with $1\le q\le\binom n2-\ex(n,F)$.
	We always have
	\begin{equation}\label{eq:basic}
	h_F(n,q)\le t_F(n,q),\qquad q c(n,F)\le t_F(n,q).
	\end{equation}
	For the second inequality, consider the copies that contain
	one specified added edge and no other added edge. Each added
	edge gives at least $c(n,F)$ such copies, and the resulting
	collections are disjoint. In particular,
	$h_F(n,q)<q c(n,F)$ implies $h_F(n,q)<t_F(n,q)$.
	Let $Q_F(n)$ be the largest integer
	$0\le Q\le\binom n2-\ex(n,F)$ such that
	$h_F(n,q)=t_F(n,q)$ for every $1\le q\le Q$.
	Thus $Q_F(n)$ measures the initial range in which adding
	edges to an extremal $F$-free graph minimizes the number
	of copies of $F$.

	An edge of $F$ is \emph{color-critical} if its deletion lowers
	$\chi(F)$. A graph is color-critical if it has such an edge.
	For a color-critical graph $F$, Mubayi~\cite{Mubayi} proved
	$h_F(n,q)\ge q c(n,F)$ for $1\le q\le\delta_F n$.
	Pikhurko and Yilma~\cite{PY} proved
	$h_F(n,q)=t_F(n,q)$ in a range of this order. They also
	gave examples with $Q_F(n)=\omega(n)$.
	A non-bipartite graph $F$ is \emph{stable} if it has a unique
	extremal graph for all sufficiently large $n$ and every
	$n$-vertex $F$-free graph with $\ex(n,F)-o(n^2)$ edges can
	be changed into that graph by $o(n^2)$ edge modifications,
	up to isomorphism. Mubayi~\cite{MubayiII} conjectured that
	$h_F(n,q)\ge q c(n,F)$ for every stable graph $F$ and every
	fixed positive integer $q$, once $n$ is sufficiently large.
	Ma and Yuan~\cite{MY} disproved this conjecture.
	For every chromatic number at least four, they constructed
	a stable graph $F$ such that
	$h_F(n,q)\le(1-\delta_F)q c(n,F)$ for
	$4\le q\le\delta_F n$.
	
	Ma and Yuan also studied supersaturation for
	\emph{color-$k$-critical graphs}. For a positive integer $k$,
	a graph has this property if it contains an induced matching
	of $k$ edges whose deletion lowers its chromatic number,
	and deleting fewer than $k$ vertices leaves its chromatic
	number unchanged. A matching is induced if no edge joins
	endpoints of distinct matching edges.
	For such a graph with $\chi(F)=d+1\ge3$, Simonovits \cite{Simonovits-sy} gives $K_{k-1}\vee T_d(n-k+1)$ as the unique
	extremal graph for all sufficiently large $n$. Here $G\sqcup H$ is the disjoint union, and
	$G\vee H$ is obtained from it by adding all edges between
	$V(G)$ and $V(H)$. 
	Ma and Yuan proved $Q_F(n)=\Omega_F(n)$ for a class of
	color-$k$-critical graphs. They also constructed
	color-$k$-critical graphs with
	$Q_F(n)=\Theta_F(n^{1-1/s})$ for each integer $s\ge2$.
	
	Several subsequent results strengthened the counterexamples.
	Chen and Yuan~\cite{CY} constructed graphs with
	$h_F(n,1)<c(n,F)$ along an infinite sequence of orders.
	Li, Liu, Liu, and Wang~\cite{LLLW} obtained stable hypergraph examples
	in every uniformity for which the ratio $\frac{h_F(n,q)}{q c(n,F)}$ is
	bounded by any prescribed positive constant in a linear
	range starting at $q=1$. Zhang, Liu, Tang, and Hong~\cite{ZL}
	obtained vanishing ratios at superlinear excess for graphs and hypergraphs. Their graph
	family includes a three-chromatic example with
	$h_F(n,q)=o(c(n,F))$ for $q=o(n^{8/7})$.
	Our construction gives this stronger comparison throughout
	$1\le q\le n^{2-\varepsilon}$ for every fixed
	$\varepsilon>0$ in every chromatic number at least three.
	We state this conclusion in Corollary~\ref{cor:near2} below.
	
	The counting bound behind our construction depends on a rank
	parameter. For a graph $J$, let
	$\kappa(J)$ be its number of components, including isolated
	vertices. Its \emph{graphic rank} is
	$\rho(J)=v(J)-\kappa(J)$, the number of edges in a spanning
	forest. Here $\rho(\varnothing)=0$. For an integer $d\ge1$,
	define
	\begin{equation}\label{eq:mu}
	\mu_d(F)=\min\{\rho(F[U]):U\subseteq V(F),\ \chi(F-U)\le d-1\}.
	\end{equation}
	Here $\chi(\varnothing)=0$. This definition also applies when
	$\chi(F)\ne d+1$. Zhang, Liu, Tang, and Hong~\cite{ZL}
	use the same parameter for graph cores in hypergraph
	expansions. Their block construction leads to the following
	bound for graphs.
	
	\begin{theorem}\label{thm:general}
		Let $\chi(F)=d+1\ge3$ and suppose
		$\ex(n,F)=t_d(n)+O_F(n)$. There are constants $C_F,\eta_F>0$
		such that, for all sufficiently large $n$,
		\begin{equation}\label{eq:general}
		h_F(n,q)\le C_F n^{f-\mu_d(F)}(1+q/n)^{\mu_d(F)}
		\qquad(1\le q\le\eta_F n^2).
		\end{equation}
	\end{theorem}
	
	
	We compare this bound with $q c(n,F)$ under an exact
	extremal hypothesis. For example, we allow
	the principal classes of an extremal graph to contain
	graphs of bounded maximum degree.
	Write $\Ext(n,F)$ for the family
	of extremal $F$-free graphs, up to isomorphism. For integers
	$b,s\ge0$, let $\phi_b(s)$ be the maximum number of edges
	in an $s$-vertex graph of maximum degree at most $b$.
	For $s>b$, we have $\phi_b(s)=\lfloor bs/2\rfloor$
	(see~\cite[Lemma 2.1]{SF}).
	For fixed integers $r,b\ge0$, $d\ge2$, and an integer
	$n\ge r$, let $\mathcal B(n-r,b,d)$ consist of the nonnegative integer
	tuples $(n_1,\ldots,n_d)$ with sum $n-r$ that maximize
	$\sum_{p<q}n_pn_q+\sum_p\phi_b(n_p)$.
	
	\begin{definition}\label{def:canonical}
		The family $\HH(n,r,b,d)$ consists of all graphs $H$ with
		a partition $V(H)=C\sqcup V_1\sqcup\cdots\sqcup V_d$
		satisfying the following conditions.
		\begin{enumerate}[label=\textup{(\roman*)}]
			\item $|C|=r$ and
			$(|V_1|,\ldots,|V_d|)\in\mathcal B(n-r,b,d)$.
			\item $H[C]$ is complete, and every vertex of $C$ is adjacent
			to every vertex outside $C$.
			\item All edges between distinct sets $V_p$ and $V_q$ are
			present.
			\item $\Delta(H[V_p])\le b$ and
			$e(H[V_p])=\phi_b(|V_p|)$ for every $p\in[d]$.
		\end{enumerate}
		We call $C$ the \emph{core} and the sets $V_p$ the
		\emph{principal classes}. The core may be empty.
		Edges within a principal class are called internal, and
		edges between distinct principal classes are called crossing.
	\end{definition}
	
	Our exact extremal hypothesis is
	\begin{equation}\label{eq:E}
	d\ge2,\quad b,r\ge0,\quad \chi(F)=d+1,\qquad
	\Ext(n,F)=\HH(n,r,b,d)
	\end{equation}
	for all sufficiently large $n$. The equality specifies the
	entire extremal family. The extremal graphs of a
	color-$k$-critical graph are the case $r=k-1$ and $b=0$.
	Condition~\eqref{eq:E} also permits $b>0$ and specifies
	the extremal family directly. The following theorem gives
	supersaturation bounds under this broader hypothesis.
	For any nonempty graph $J$, let
	$\sigma(J)=\min\{|X|:X\subseteq V(J),\ \chi(J-X)<\chi(J)\}$.
	
	\begin{theorem}\label{thm:ratio}
		Assume~\eqref{eq:E}, and let $\mu=\mu_d(F)$.
		Suppose that some fixed real $\gamma>2$ and constant
		$\lambda_F>0$ satisfy $c(n,F)\ge\lambda_F n^{f-\gamma}$
		for all sufficiently large $n$. There are constants
		$C_F,\eta_F>0$ such that
		\begin{equation}\label{eq:Hstar-ratio}
		\frac{h_F(n,q)}{q c(n,F)}
		\le C_F\left(\frac{n^{\gamma-\mu}}q+
		\frac{q^{\mu-1}}{n^{2\mu-\gamma}}\right)
		\qquad(1\le q\le\eta_F n^2).
		\end{equation}
		In particular, if $b=0$ and $a=r+1$, then $\sigma(F)=a$
		and $c(n,F)=\Theta_F(n^{f-a-1})$. If also $a\ge2$ and
		$\mu\ge a+1$, then
		\begin{equation}\label{eq:ratio}
		\frac{h_F(n,q)}{q c(n,F)}
		\le C_F\left(\frac{n^{a+1-\mu}}q+
		\frac{q^{\mu-1}}{n^{2\mu-a-1}}\right).
		\end{equation}
	\end{theorem}
	
	The two terms in~\eqref{eq:Hstar-ratio} give an explicit
	range in which Mubayi's proposed lower bound fails.
	
	\begin{corollary}\label{q}
		Assume the hypotheses of Theorem~\ref{thm:ratio} and suppose
		$\mu\ge\gamma$. Let
		$\beta=(2\mu-\gamma)/(\mu-1)=2-(\gamma-2)/(\mu-1)\in(1,2)$.
		There are a fixed positive integer $q_0$ and a constant
		$\delta_F>0$ such that
		$h_F(n,q)<q c(n,F)\le t_F(n,q)$ for
		$q_0\le q\le\delta_F n^\beta$ and all sufficiently large $n$.
		We may take $q_0=1$ if $\mu>\gamma$.
	\end{corollary}
	
	When the principal classes are independent, write
	\begin{equation}\label{eq:E0}
	\Ext(n,F)=\{H_a(n)\},\qquad
	H_a(n)=K_{a-1}\vee T_d(n-a+1),\qquad a\ge2.
	\end{equation}
	This is the case $b=0$ and $r=a-1$ of~\eqref{eq:E}.
	It includes every color-$a$-critical graph with
	$\chi(F)=d+1$. Here $\gamma=a+1$ in
	Theorem~\ref{thm:ratio}, so Corollary~\ref{q} gives the
	exponent $2-(a-1)/(\mu_d(F)-1)$. The failure range starts
	at a fixed excess when $\mu_d(F)=a+1$ and at $q=1$ when
	$\mu_d(F)>a+1$. Under the same extremal hypothesis,
	Theorem~\ref{thm:t} gives $t_F(n,q)\sim q c(n,F)$ for
	$q=o(n)$. For principal classes of bounded positive degree, a uniform power
	law for $c(n,F)$ does not always hold.
	Theorem~\ref{thm:parity}
	gives a ten-vertex example with different orders according
	to $n\bmod6$.

	We obtain large values of $\mu_d(F)$ by taking $F=A\vee B$,
	where $A$ is a union of $a$ stars and $\chi(B)=d-1$.
	Under the leaf inequalities in Section~\ref{sec:joins} and
	the condition $\sigma(B)\ge a$, the exact extremal result
	stated there gives~\eqref{eq:E0}. Choosing
	$\varepsilon\mu_d(F)>a+1$ and applying
	Theorem~\ref{thm:general} gives the following consequence.
	
	\begin{corollary}\label{cor:near2}
		For every $d\ge2$ and $0<\varepsilon<1$, there is a fixed
		connected stable graph $F$ with $\chi(F)=d+1$ such that
		$h_F(n,q)=o(c(n,F))$ uniformly for
		$1\le q\le n^{2-\varepsilon}$.
	\end{corollary}
	
	This strengthens the known graph
	counterexamples to Mubayi's conjecture in both the range
	of $q$ and the comparison with $c(n,F)$.
	Proposition~\ref{prop:leafopt} determines the best exponents
	given by these bounds for a fixed number of stars.

	Our rank criterion also extends the study of equality
	thresholds to all graphs satisfying~\eqref{eq:E0}.
	Under this hypothesis, $\sigma(F)=a$, as proved in
	Lemma~\ref{lem:cost}.
	Proposition~\ref{prop:boundary} gives $\mu_d(F)\ge a$.
	Together with Corollary~\ref{q}, this shows that
	$Q_F(n)\to\infty$ requires $\mu_d(F)=a$. 
	Theorem~\ref{thm:necessary} proves this necessary condition
	and shows that every minimizing induced subgraph
	in~\eqref{eq:mu} is then a disjoint union of cliques.
	At $\mu_d(F)=a$, we compare the different orders of
	$Q_F(n)$ within the same rank formulation.
	
	\begin{theorem}\label{thm:boundary-thresholds}
		In each of the following cases, there is a stable graph $F$
		with $\chi(F)=d+1$ and $\mu_d(F)=\sigma(F)=a$ for suitable
		integers $d\ge2$ and $a\ge1$.
		\begin{enumerate}[label=\textup{(\roman*)}]
			\item $Q_F(n)=O_F(1)$.
			\item For any integer $s\ge2$, $Q_F(n)=\Theta_F(n^{1-1/s})$.
			\item $Q_F(n)=\Theta_F(n)$.
			\item $Q_F(n)=\omega(n)$, with $a=1$.
		\end{enumerate}
		Every positive integer $a$ is realized in at least one of
		these cases.
	\end{theorem}
	
	The bounded and sublinear examples come from Ma and Yuan
	\cite[Theorems 1.4 and 6.1]{MY}. The superlinear examples
	are due to Pikhurko and Yilma~\cite[Theorem 4.9]{PY}.
	Our contribution within the color-$k$-critical family is
	to determine the order of the threshold for a class of
	color-$2$-critical graphs. Let $D$ be connected and
	three-chromatic, and suppose its color-critical edges form a
	nonempty matching.
	Then $F=D\sqcup D$ is
	color-$2$-critical. 
	Our construction gives
	$Q_F(n)=\Theta_D(n)$. 
	In particular, let $K^+_{s,2}$ be obtained from $K_{s,2}$
	by adding an edge to the part of order $s$.
	Pikhurko and Yilma proved that $Q_{K^+_{s,2}}(n)=\omega(n)$
	for $s\in\{3,4,5\}$. Theorem~\ref{thm:double} gives
	$Q_{2K^+_{s,2}}(n)=\Theta_s(n)$ for these graphs.
	Thus taking two disjoint copies can reduce the order of
	the equality threshold.
	
	All graphs are finite and simple. For a graph $J$, write
$V(J)$ and $E(J)$ for its vertex and edge sets, and let
$v(J)=|V(J)|$ and $e(J)=|E(J)|$. Let $\chi(J)$ be its
chromatic number. For $U\subseteq V(J)$, the graph $J[U]$
is the subgraph induced by $U$, and $J-U=J[V(J)\setminus U]$.
For a subgraph $L\subseteq J$, we also write $J-L$ for
$J-V(L)$. The notation $J-xy$ denotes the deletion of an edge $xy$,
and $J+xy$ denotes the addition of a nonedge $xy$.
For $x\in V(J)$, let $N_J(x)$ be its neighborhood and put
$d_J(x)=|N_J(x)|$. Let $\Delta(J)$ be the maximum degree, with $\Delta(\varnothing)=0$.
For a positive integer $k$, write $[k]=\{1,\ldots,k\}$.	We write $K_s$ for the complete graph of order $s$ and
	$K_{s,t}$ for the complete bipartite graph with parts of
	orders $s$ and $t$. More generally, $K(n_1,\ldots,n_d)$
	is the complete multipartite graph with those part sizes.
	For a positive integer $d$, let $T_d(n)$ be the balanced
	complete $d$-partite graph, whose part sizes differ by at
	most one, and let
	$t_d(n)=e(T_d(n))$.	We use $I_b$ for an independent graph
	of order $b$, $P_b$ for a path of order $b$, and $K_{1,l}$
	for a star with $l$ leaves.
	For a graph $J$, let $\tau(J)$ and $\alpha(J)$ be its
	vertex-cover and independence numbers, respectively.
	Unless stated otherwise, all graph parameters are fixed as
	$n$ tends to infinity. We use the usual asymptotic notation.
	Subscripts on $O$, $\Omega$, $\Theta$, and constants indicate
	their allowed dependence on fixed parameters. Constants such
	as $C_F$ may change from one occurrence to the next.
	Estimates involving $q$ are uniform over the stated range.
	For an integer $j\ge0$, let
	$(x)_j=x(x-1)\cdots(x-j+1)$, with $(x)_0=1$.
	
	Section~\ref{sec:general} proves the counting bounds and
	determines the single-edge cost $c(n,F)$ in the parity example.
	Section~\ref{sec:joins} applies the exact extremal theorem
	of Zhang, Liu, and Hong~\cite[Theorem 1.4]{SF} to star-forest
	joins and proves Corollary~\ref{cor:near2}.
	Section~\ref{sec:necessary} proves the necessary rank
	condition and establishes the threshold comparisons in
	Theorem~\ref{thm:boundary-thresholds}.

	\section{Counting bounds and \texorpdfstring{$c(n,F)$}{c(n,F)}}\label{sec:general}
	
	We first prove the rank bound and compare it with $q c(n,F)$
	under the exact extremal hypothesis~\eqref{eq:E}. We also
	estimate $t_F(n,q)$ by counting copies that use several
	added edges. We then give an example in which the order
	of $c(n,F)$ depends on $n$.
	
	\subsection{General counting bounds}
	
	The basic estimate counts embeddings into disjoint unions
	of cliques of bounded order. We use it to prove Theorem~\ref{thm:general},
	then bound $c(n,F)$.
	These bounds yield Theorem~\ref{thm:ratio} and
	Corollary~\ref{q}. We finish by proving the estimate for
	$t_F(n,q)$ in Theorem~\ref{thm:t}.
	
	\begin{lemma}\label{lem:block}
		Suppose $J$ is contained in a disjoint union of cliques of order at
		most $D$ on at most $n$ vertices. For any fixed graph $Q$, the number
		of injective embeddings of $Q$ into $J$ is at most
		$n^{\kappa(Q)}D^{\rho(Q)}$.
	\end{lemma}
	\begin{proof}
		Choose one vertex in each connected component of $Q$. Its image has
		at most $n$ choices. Every other vertex in that component must be
		in the same clique and has at most $D$ choices. Ignoring
		collisions and further adjacency conditions gives an upper bound.
		This argument also includes isolated vertices.
	\end{proof}
	
	\begin{proof}[Proof of Theorem~\ref{thm:general}]
		Start with $T_d(n)$ and choose a part $V_1$ of order $N$.
		We need to add $E=\ex(n,F)-t_d(n)+q=O_F(n+q)$ edges inside $V_1$.
		Here $E>0$, since $T_d(n)$ is $F$-free and $q\ge1$.
		Let $D=\lceil2E/N\rceil+1$. Choose $\eta_F$ small enough that
		$q\le\eta_F n^2$ implies $D\le N$ for large $n$.
		Partition $V_1$ into sets of orders between $D$ and $2D-1$.
		Such a partition exists: first take sets of order $D$, then
		merge any smaller remainder with one of them.
		Make each set a clique. This gives at least $N(D-1)/2\ge E$
		internal edges. Delete edges until exactly $E$ remain.
		The resulting graph $G$ has $\ex(n,F)+q$ edges.
		Every internal clique has order less than $2D$, where
		$D=O_F(1+q/n)$. Decrease $\eta_F$ so that $2D\le n$.
		
		For any embedding of $F$, let $U$ be the vertices sent into $V_1$.
		The other $d-1$ classes are independent, so
		$\chi(F-U)\le d-1$. Lemma~\ref{lem:block} bounds the total choices
		for this $U$ by
		\[
		n^{\kappa(F[U])}(2D)^{\rho(F[U])} n^{f-|U|}
		=n^{f-\rho(F[U])}(2D)^{\rho(F[U])}
		\le n^{f-\mu_d(F)}(2D)^{\mu_d(F)}.
		\]
		Sum over at most $2^f$ sets $U$. Dividing by $|\Aut(F)|$ proves~\eqref{eq:general}.
	\end{proof}
	We next derive the part sizes and the edge count
	under~\eqref{eq:E}. Let $N=n-r$. A balanced size tuple has at least
	$t_d(N)+bN/2-d/2$ edges outside the core, whereas any tuple
	has at most $\sum_{i<j}n_i n_j+bN/2$ such edges.
	An optimizing tuple therefore has at most $O_F(1)$ fewer
	crossing edges than a balanced tuple. The identity
	$\sum_{i<j}n_i n_j=(N^2-\sum_i n_i^2)/2$
	gives $n_i=n/d+O_F(1)$. Adding the core edges and the
	internal edge counts gives
	$\ex(n,F)=t_d(n)+\bigl(r/d+b/2\bigr)n+O_F(1)$.
	
	Every fixed graph $J$ of maximum degree at most $b$ is a
	subgraph of a fixed finite $b$-regular graph. To see this,
	take two disjoint copies of $J$ and join each vertex of degree less than $b$
	to its counterpart. Repeat this operation on the current graph.
	At each step, the degree of every vertex of degree less than
	$b$ increases by one. After at most $b$ steps, the resulting
	graph $R$ is $b$-regular.
	For every sufficiently large $s$, its disjoint union with a graph of maximum degree at most $b$
	on the remaining $s-v(R)$ vertices that attains
	$\phi_b(s-v(R))$ has exactly $\lfloor bs/2\rfloor$
	edges. This also covers $b=0$.
	
	Consequently, deleting at most $r$ vertices from $F$ cannot
	leave a graph with a partition into $d$ sets of internal
	maximum degree at most $b$. Otherwise, put the deleted vertices
	in the core and complete each internal graph as above in a
	large optimizing class. This embeds $F$ in a member of the
	assumed extremal family, a contradiction.
	
	\begin{lemma}\label{lem:cost}
		Under~\eqref{eq:E}, 
		every copy of $F$ in an extremal graph plus one edge uses all
		$r$ core vertices. Moreover, there is a constant $C_F>0$ such that
		$c(n,F)\le C_F n^{f-r-b-2}$.
		If $b=0$ and $a=r+1$, then $\sigma(F)=a$ and
		$c(n,F)=\Theta_F(n^{f-a-1})$.
	\end{lemma}
	\begin{proof}
		
		Add a nonedge $xy$ to a graph $H\in\Ext(n,F)$. It lies inside one
		principal class. Every new copy uses $xy$. If a copy uses
		$k<r$ core vertices, delete their preimages and the preimage
		of $x$. The remaining graph has the forbidden partition just
		described, after at most $r$ deletions. Thus every copy uses
		all $r$ core vertices.
		The internal subgraphs of the copy cannot all have maximum
		degree at most $b$. Hence some vertex has at least $b+1$
		internal neighbors. Its image is $x$ or $y$, and the images
		of this star's $b+2$ vertices have only a bounded number of choices.
		The $r$ core images also have a bounded number of choices.
		The remaining images give at most $C_F n^{f-r-b-2}$ copies.
		
		When $b=0$, the forbidden partition is a proper $d$-coloring.
		The preceding deletion argument shows $\sigma(F)\ge r+1$.
		Extremality gives a copy in $H+xy$. Deleting its core preimages
		and the preimage of $x$ leaves a $d$-colorable graph, so
		$\sigma(F)=r+1=a$.
		For the lower bound, fix the core images, the endpoints of
		the added edge, and the class assignments of one copy. Each remaining vertex can be
		chosen in its assigned class, avoiding the bounded number
		of vertices already used. All required edges remain present.
		Since each class has order $n/d+O_F(1)$, this gives
		$\Omega_F(n^{f-r-2})=\Omega_F(n^{f-a-1})$ copies, uniformly
		in the added edge. Together with the upper bound, this proves
		the assertion about $c(n,F)$.
	\end{proof}
	
	\begin{proof}[Proof of Theorem~\ref{thm:ratio}]
		As shown above, $\ex(n,F)=t_d(n)+O_F(n)$ under~\eqref{eq:E}.
		Theorem~\ref{thm:general} therefore applies. Dividing its
		bound by $q c(n,F)$ and using the assumed lower bound on
		$c(n,F)$, together with
		$(1+x)^\mu\le2^{\mu-1}(1+x^\mu)$ for $x\ge0$, gives
		\eqref{eq:Hstar-ratio}. For $b=0$, Lemma~\ref{lem:cost} gives
		the exact order of $c(n,F)$ and $\sigma(F)=a=r+1$. If $a\ge2$, take
		$\gamma=a+1>2$ in the general comparison. This gives
		\eqref{eq:ratio} and the remaining assertions of the theorem.
	\end{proof}
	\begin{proof}[Proof of Corollary~\ref{q}] Here $\mu\ge1$, since every feasible
		$U$ in the rank definition induces a graph of chromatic number
		at least two.
		For $\mu\ge\gamma>2$, the definition of $\beta$ gives
		$1<\beta<2$, and the second term in~\eqref{eq:Hstar-ratio}
		is $(q/n^\beta)^{\mu-1}$.
		If $\mu=\gamma$, the first term is $1/q$. Choose $q_0$
		sufficiently large and then $\delta_F$ sufficiently small that
		$C_F/q_0+C_F\delta_F^{\mu-1}<1$.
		If $\mu>\gamma$, the first term is at most
		$n^{\gamma-\mu}=o(1)$ uniformly for $q\ge1$.
		Choose $C_F\delta_F^{\mu-1}<1/2$.
		The stated ranges lie below $\eta_F n^2$ for large $n$.
		Finally, apply~\eqref{eq:basic}.

	\end{proof}
	\begin{theorem}\label{thm:t}
		Under~\eqref{eq:E0}, there is a constant $C_F>0$ such that,
		for all sufficiently large $n$ and every integer $q$ with
		$1\le q\le\binom n2-\ex(n,F)$,
		\begin{equation}\label{eq:t}
		q c(n,F)\le t_F(n,q)
		\le q c(n,F)+C_F q(q-1)n^{f-a-2}
		\left(1+\frac qn\right)^{a-2}.
		\end{equation}
		For $q\le n$, this gives
		$t_F(n,q)=(1+O_F((q-1)/n))q c(n,F)$.
	\end{theorem}
	\begin{proof}
		The lower bound follows from~\eqref{eq:basic}. For the upper
		bound, choose a principal class in which adding one edge attains $c(n,F)$.
		For a sufficiently small constant $\varepsilon_F>0$, that part
		accommodates a matching of $q$ edges whenever $q\le\varepsilon_F n$.
		Add such a matching. Copies using exactly one new edge
		contribute exactly $q c(n,F)$.
		
		Consider a copy using $k\ge2$ matching edges and $j$ core vertices.
		Deleting the $j$ core preimages and one endpoint of each new
		edge leaves a $d$-partite graph. Thus $j+k\ge a$. For each choice
		of the $k$ edges, their roles in the copy, and the core images,
		at least $2k+\max\{0,a-k\}$ images are prescribed. The number of
		such copies is at most $C_F\binom qk n^{f-a-k}$. Summing over
		$2\le k\le\lfloor f/2\rfloor$ gives
		$O_F(q(q-1)n^{f-a-2})$ for $q\le\varepsilon_F n$.
		
		Suppose now that $q>\varepsilon_F n$. Choose $q$ edges within
		the principal classes so that the sum of squared degrees in
		the added graph $J$ is minimum. Transferring an edge from a vertex of higher degree
		to one of lower degree shows that the degrees in each class differ
		by at most one. Each class has order $n/d+O_F(1)$, so
		$\Delta(J)=O_F(1+q/n)$.
		
		Fix the preimages of the core and the class of every other
		vertex of a copy of $F$. Let $j$ count the vertices sent to
		the core. Let $k$ be the sum of the ranks of the subgraphs
		of $F$ induced by the vertices assigned to each principal
		class. Then $j+k\ge a$. Indeed, one can delete the $j$ core preimages and
		a vertex cover of size at most $k$ in the internal graphs to
		obtain a $d$-colorable graph. Choose one image for a root in
		each internal component and extend along a spanning tree.
		The core images have only a bounded number of choices. The other
		images give at most $n^{f-j-k}\Delta(J)^k$ choices. Since
		$0\le j\le a-1$ and $\Delta(J)\le n$, this is at most
		$n^{f-a}\Delta(J)^{a-j}$. There are only a bounded number of
		assignments, so the total is $O_F(n^{f-a}(1+q/n)^a)$.
		In this range, $(1+q/n)^2=O_F(q(q-1)/n^2)$. This gives the
		upper bound in~\eqref{eq:t}. The final assertion follows by
		dividing by $q c(n,F)=\Theta_F(qn^{f-a-1})$.
	\end{proof}
	
	\begin{remark}
		Theorems~\ref{thm:ratio} and~\ref{thm:t} describe the two
		counting functions. For $q=o(n)$, Theorem~\ref{thm:t} gives
		$t_F(n,q)\sim q c(n,F)$. Under the rank condition in
		Theorem~\ref{thm:ratio}, graphs with the same number of
		edges can contain fewer copies of $F$.
	\end{remark}
	
	\subsection{A parity example for \texorpdfstring{$c(n,F)$}{c(n,F)}}
	
	Under~\eqref{eq:E0}, Lemma~\ref{lem:cost} determines a fixed
	power of $n$ for $c(n,F)$. For principal classes of bounded
	positive degree, this power can depend on the parity of the
	class sizes. The following example establishes this dependence
	for the extremal family $\mathcal H^*(n,0,1,3)$.
	
	Let $A=a_1a_2a_3a_4$ be a path. Let $B$ be the double star
	with adjacent centers $u,v$, private leaves $p_1,p_2$ at $u$,
	and private leaves $q_1,q_2$ at $v$. Let $F=A\vee B$.
	Thus $v(F)=10$ and $\chi(F)=4$.
	Define
	\begin{equation}\label{eq:matching-maximum}
	E(n)=\max_{n_1+n_2+n_3=n}
	\left\{\sum_{i<j}n_in_j+\sum_i\lfloor n_i/2\rfloor\right\},
	\end{equation}
	where $n_1,n_2,n_3$ range over nonnegative integers.
	The family $\mathcal H^*(n,0,1,3)$ consists of the complete joins
	of three maximum matchings whose class sizes attain this maximum.
	
	\begin{theorem}\label{thm:parity}
		For all sufficiently large $n$,
		$\Ext(n,F)=\mathcal H^*(n,0,1,3)$, and
		\begin{equation}\label{eq:parity-cost}
		c(n,F)=
		\begin{cases}
		\Theta_F(n^6),&n\equiv0\pmod6,\\
		\Theta_F(n^5),&n\not\equiv0\pmod6.
		\end{cases}
		\end{equation}
	\end{theorem}
	A family of vertex-disjoint connected induced subgraphs of $G$
	is \emph{symmetric in $G$} if they are pairwise anticomplete and
	there are isomorphisms between them under which corresponding
	vertices have the same neighbors outside their union.
	We use the following form of Zhang's symmetric-subgraph lemma.
	\begin{lemma}[Zhang, {\cite[Lemma 1.2]{Zhang}}]\label{lem:symmetric-subgraphs}
		Let $L$ be a graph with $\chi(L)=r+1\ge3$ and $t=v(L)$. Suppose
		\[
		\begin{aligned}
		L&\subseteq P_t\vee T_{r-1}((r-1)t),\\
		L&\subseteq (tK_{1,t})\vee(tK_{1,t})\vee T_{r-2}((r-2)t).
		\end{aligned}
		\]
		Here $tK_{1,t}$ is the disjoint union of $t$ copies of
		$K_{1,t}$, and the last factor is omitted when $r=2$.
		For every positive integer $N_0$ there is a constant $C=C(L,N_0)$
		such that every sufficiently large extremal $L$-free graph $G$
		contains an induced subgraph $G_1\vee\cdots\vee G_r$ with the
		following properties.
		\begin{enumerate}[label=\textup{(\roman*)}]
			\item The graphs $G_1,\ldots,G_r$ have the same order $S\le C$.
			\item For each $i\in[r]$, the graph $G_i$ is a disjoint union of at least
			$N_0$ copies of a connected graph $H_i$. These copies are
			symmetric in $G$.
		\end{enumerate}
	\end{lemma}
	
	This follows from the single-graph case of Zhang's lemma.
	That lemma bounds the orders of the connected components
	in terms of $L$. Taking its size parameter sufficiently large
	therefore gives at least $N_0$ copies in each class.
	The common order $S$ is bounded in terms of $L$ and $N_0$.
	
	\begin{proof}[Proof of Theorem~\ref{thm:parity}]
		\textit{The matching construction.} The join of three graphs of maximum degree at most one is $F$-free.
		Suppose otherwise, and consider the classes that meet both $A$ and
		$B$ in a copy of $F$. Each such class contains exactly one vertex
		from each factor, since all edges between the factors belong to $F$.
		As both factors have more than three vertices, each has a class
		that meets only that factor. Thus at most one class meets both.
		If there is no such class, one factor lies in a single class.
		This is impossible because both factors contain $P_3$.
		If there is one such class, all but one vertex of $B$ lie in a
		single class. The graph $B$ contains two vertex-disjoint copies
		of $P_3$, so one of them lies in that class, a contradiction.
		In particular, $\ex(n,F)\ge E(n)$.
		
		We use the following partitions of $V(F)$. Each entry gives a
		set and the subgraph of $F$ it induces. To embed $F$ in a complete
		join, it suffices to embed each of these three subgraphs in its own
		class.
		
		\begin{center}\small
			\begin{tabular}{@{}clll@{}}
				\toprule
				& First set & Second set & Third set\\
				\midrule
				(I)&$\{a_2,v,p_1\}:P_3$
				&$\{a_1,a_3,a_4\}:K_2\sqcup I_1$
				&$\{u,p_2,q_1,q_2\}:K_2\sqcup I_2$\\
				(II)&$\{a_2,u,v\}:K_3$
				&$\{a_1,a_3,a_4\}:K_2\sqcup I_1$
				&$\{p_1,p_2,q_1,q_2\}:I_4$\\
				(III)&$\{a_2,v,p_1,p_2\}:K_{1,3}$
				&$\{a_1,a_3,a_4\}:K_2\sqcup I_1$
				&$\{u,q_1,q_2\}:I_3$\\
				\bottomrule
			\end{tabular}
		\end{center}
		
		Suppose $G_1\vee G_2\vee G_3$ is $F$-free, where each $G_i$ has
		order $S\ge4$ and is a disjoint union of copies of a connected
		graph $H_i$. No $H_i$ contains $P_4$. Otherwise, embed $A$ in
		that class and the two bipartition classes of $B$ in the other
		two classes. A connected $P_4$-free graph is a star or a triangle.
		If all three $H_i$ have edges, partition~\textup{(I)} excludes a
		$P_3$ in any $H_i$. Thus all $H_i=K_2$. If exactly two $H_i$
		have edges, partitions~\textup{(II)} and~\textup{(III)} exclude
		triangles and stars with at least three leaves in those two
		classes. Each of the two graphs is then $K_2$ or $P_3$, so each
		of their classes has at most $2S/3$ edges. If at most one $H_i$
		has edges, the classes together have at most $S$ edges.
		We have proved that
		\begin{equation}\label{eq:block-gap}
		\text{either all }H_i=K_2,\qquad
		\text{or }\sum_{i=1}^3 e(G_i)\le4S/3.
		\end{equation}
		
		A balanced triple attains the maximum in~\eqref{eq:matching-maximum}.
		Indeed, moving one vertex from a class of size $x$ to a class of
		size $y\le x-2$ gains $x-y-1$ crossing edges and loses at most one
		matching edge. Repeating the move gives a balanced triple without
		decreasing the total number of edges. The move gives a strict
		increase when $x-y\ge3$, so every maximizing triple has class
		sizes $n/3+O(1)$.
		
		Take a balanced triple on $n-3S$ vertices and add $S$ vertices to
		each class. The resulting triple is balanced on $n$ vertices.
		The number of crossing edges increases by $2Sn-3S^2$, and the
		three maximum matchings gain at least $3(S-1)/2$ edges in total.
		Consequently, for $n\ge3S$,
		\begin{equation}\label{eq:seed-loss}
		E(n)-E(n-3S)\ge2Sn-3S^2+3(S-1)/2.
		\end{equation}
		If $S$ is even, the difference is exactly $2Sn-3S^2+3S/2$.
		
		\noindent\textit{Extremal graphs.} Since $B$ is bipartite, $F\subseteq P_{10}\vee K(10,10)$.
		The sets $\{v,p_1,p_2,q_1,q_2\}$, $\{u,a_2,a_4\}$, and
		$\{a_1,a_3\}$ induce $P_3\sqcup I_2$, $P_3$, and $I_2$,
		respectively. Hence
		$F\subseteq (10K_{1,10})\vee(10K_{1,10})\vee I_{10}$.
		Apply Lemma~\ref{lem:symmetric-subgraphs} with $L=F$ and $N_0=12$.
		Let $G\in\Ext(n,F)$ and let $U=G_1\vee G_2\vee G_3$ be the
		induced subgraph supplied by the lemma. Its classes have a common
		order $12\le S\le C$.
		
		Suppose some $H_i$ has an edge. We claim that every vertex outside
		$U$ is anticomplete to at least one $G_j$. Suppose $x$ has a
		neighbor in each class. Choose a neighbor $z$ of $x$ in one copy
		of $H_i$ and a neighbor $y$ of $z$ in that copy. By symmetry, $x$
		has a neighbor $w$ in a different copy of $H_i$. Then $yzxw$ is
		a copy of $A$. By symmetry, $x$ also has at least $12$ neighbors
		in each of the other two classes. Choose three in each class to
		embed the two bipartition classes of $B$. All of these vertices
		are adjacent to $x$ by choice and to $y,z,w$ because the classes
		are completely joined. This gives a copy of $F$, a contradiction.
		
		If all $H_i=K_1$, every vertex outside $U$ is complete or
		anticomplete to each class. At most one vertex outside $U$ is
		complete to all three classes. Indeed, two such vertices and two
		vertices of $G_1$ give a $P_4$, which extends to $F$ using $G_2$
		and $G_3$. Thus deleting $U$ removes at most $2Sn-3S^2+S$ edges.
		If some $H_i$ has an edge, the claim gives at most $2S$ neighbors
		in $U$ for every outside vertex. In this case deleting $U$
		removes at most $2Sn-3S^2+\sum_i e(G_i)$ edges. Using
		\eqref{eq:block-gap}, \eqref{eq:seed-loss}, and $S\ge12$, we obtain
		\begin{equation}\label{eq:strict-deletion}
		e(G)-e(G-U)\le E(n)-E(n-3S)-1
		\end{equation}
		unless all $H_i=K_2$. The last unit follows by integrality, since
		$3(S-1)/2>4S/3$.
		
		If all $H_i=K_2$, then $S$ is even and $\sum_i e(G_i)=3S/2$.
		Thus deleting $U$ removes at most $2Sn-3S^2+3S/2$ edges.
		By the even case of~\eqref{eq:seed-loss}, this is $E(n)-E(n-3S)$.
		If the deletion bound is strict,
		\eqref{eq:strict-deletion} holds. Suppose equality holds.
		Every vertex outside $U$ then has $2S$ neighbors in $U$, so it
		is complete to two classes and anticomplete to the third.
		Assign each such vertex to the class to which it is anticomplete.
		Together with the classes of $U$, these assignments give a
		partition $V(G)=V_1\sqcup V_2\sqcup V_3$.
		
		For each $i$, there are no edges between $G_i$ and the vertices
		assigned to it. Since $G_i$ is a matching, any $P_3$ in $G[V_i]$
		lies outside $U$. Such a path is complete to the other two
		classes of $U$. Partition~\textup{(I)} extends the path to a
		copy of $F$ by using a matching edge and extra vertices in each
		of those classes. Thus $\Delta(G[V_i])\le1$ for each $i$, and
		\[
		e(G)\le\sum_{i<j}|V_i||V_j|
		+\sum_i\lfloor |V_i|/2\rfloor\le E(n).
		\]
		The matching construction gives $e(G)=\ex(n,F)\ge E(n)$, so both
		inequalities are equalities. Therefore all crossing edges are
		present, each $G[V_i]$ is a maximum matching, and the class sizes
		attain~\eqref{eq:matching-maximum}. This puts $G$ in $\HH(n,0,1,3)$.
		
		To finish, suppose $G\notin\HH(n,0,1,3)$. Then
		\eqref{eq:strict-deletion} holds, and $G-U$ is $F$-free. Hence
		\[
		\ex(n-3S,F)-E(n-3S)\ge \ex(n,F)-E(n)+1.
		\]
		The difference $\ex(j,F)-E(j)$ is a nonnegative integer for every
		$j$. It is positive at $j=n-3S$, so every extremal graph at that
		order also lies outside $\HH(j,0,1,3)$. Repeat the argument as
		long as the order is above a fixed threshold at which the lemma
		applies. Choose this threshold larger than $3C$.
		Each step removes at most $3C$ vertices and increases the
		difference by at least one. The difference is bounded on the fixed
		finite range of terminal orders, but the number of steps tends to
		infinity with the initial order. This contradiction proves
		$\Ext(n,F)\subseteq\HH(n,0,1,3)$ for all sufficiently large $n$.
		Every member of $\HH(n,0,1,3)$ is $F$-free with $E(n)$ edges, so
		the reverse inclusion follows.
		
		\noindent\textit{The single-edge count.} Add an edge to $H\in\Ext(n,F)$. The edge lies in one of the
		matching classes. Each class has at most one unmatched vertex.
		If the edge joins an unmatched vertex to a matched vertex, it
		creates a $P_3$. Otherwise it joins vertices in two distinct
		matching edges and creates a $P_4$.
		
		Every copy of $F$ uses the added edge. Its embedding induces a
		partition of $V(F)$ into three sets according to the classes of
		the images. The internal component containing the preimage of
		the added edge cannot be $K_2$. Otherwise, we could move its two
		vertices to an unused original matching edge in the same class,
		giving a copy of $F$ in $H$. Such an edge exists because the class
		has linear order and $F$ has fixed order. Thus the component is
		$P_3$ or $P_4$. All other internal components are matching edges
		or isolated vertices.
		
		Suppose the component is $P_3$. We claim that there are at least
		two other internal edges. If there is at most one, delete the
		center of the $P_3$ and, if the other edge exists, one endpoint
		of that edge. The three classes are now independent. Deleting
		any single vertex of $F$ leaves an edge in each of $A$ and $B$,
		so it does not lower $\chi(F)$. Thus two vertices were deleted.
		Deleting one from each factor also leaves an edge in each
		factor. Hence the deleted pair is a vertex cover of $A$ or of
		$B$. The only two-vertex cover of $B$ is $\{u,v\}$, since omitting
		either center requires both of its private leaves and an endpoint
		of $uv$.
		
		If the pair covers $A$, the two remaining vertices of $A$ occupy
		one class. The two bipartition classes of $B$, each of order
		three, occupy the other two. Reinserting either deleted vertex
		in a class of $B$ would give internal degree at least three.
		Both must therefore return to the class of $A$, which creates
		an internal $P_4$.
		
		If the deleted pair is $\{u,v\}$, the three classes consist of
		the two bipartition classes of $A$ and the four leaves of $B$.
		A center placed in an $A$ class has two neighbors in that class.
		A center placed in the leaf class has its two private leaves as
		neighbors. Placing the centers in different classes yields two
		disjoint internal copies of $P_3$. Placing them in the same class
		gives internal degree at least three because they are adjacent.
		Both cases contradict the assumed internal components. This
		proves the claim.
		
		When the internal component using the added edge is $P_3$, its
		three images lie in the new host component, so there are only
		a bounded number of choices for them. At least two other disjoint edges must
		map to original matching edges. Each such edge has $O(n)$ images,
		and the other three vertices have at most $O(n^3)$ choices
		together. Thus there are $O_F(n^5)$ copies of this type. If the
		new host component is $P_3$, partition~\textup{(I)} gives
		$\Omega_F(n^5)$ copies. Each of its two matching edges and each
		of its three remaining vertices has $\Theta(n)$ choices after
		excluding the vertices already used.
		
		When the internal component using the added edge is $P_4$, there
		are only a bounded number of choices for its four images. The other six
		vertices give at most $O_F(n^6)$ choices. If the new host
		component is $P_4$, put $A$ on that path and embed the two
		bipartition classes of $B$ in the other two host classes. This
		gives $\Omega_F(n^6)$ copies, so the single-edge cost in this
		case is $\Theta_F(n^6)$.
		
		If $6\mid n$, the equal even triple maximizes both the number
		of crossing edges and the number of matching edges. Every
		unequal triple has fewer crossing edges and at most $n/2$
		matching edges. Thus every extremal graph has three even
		classes, so only a $P_4$ can be created. If $6\nmid n$, a balanced
		triple has an odd class and attains $E(n)$. Adding an edge incident with the unmatched vertex
		in that class creates a $P_3$. The bounds are uniform
		over all maximizing triples, since every class has order
		$n/3+O(1)$. Taking the minimum over all extremal graphs and
		added edges proves~\eqref{eq:parity-cost}.
	\end{proof}
	
	\section{Near-quadratic failure ranges}\label{sec:joins}
	
	The estimates in Section~\ref{sec:general} give a long failure
	range when $\mu_d(F)$ is large compared with the size of the
	core. We obtain such graphs by joining a star forest to a
	suitable $(d-1)$-chromatic graph. We compute their ranks
	and prove Corollary~\ref{cor:near2}. We then determine the
	best exponents supplied by these bounds for a fixed number
	of stars.

	\begin{citedtheorem}[{Zhang, Liu, Hong, \cite[Theorem 1.4]{SF}}]
		Let $a,d\ge2$ and
		$A=\bigsqcup_{i=1}^a K_{1,l_i}$, where
		$1=l_1\le\cdots\le l_a$ and
		$(l_i-1)/2<(i-1)/d$ for $2\le i\le a$.
		Suppose $B$ is a fixed graph with
		$\chi(B)=d-1$ and $\sigma(B)\ge a$.
		Then $F=A\vee B$ is connected and stable, with
		$\chi(F)=d+1$ and $\sigma(F)=a$. For all sufficiently large $n$,
		$\Ext(n,F)=\{K_{a-1}\vee T_d(n-a+1)\}$.
	\end{citedtheorem}
	\begin{proof}
		Choose integers $m_1,\ldots,m_{d-1}$, each at least
		$a+d(l_a-1)$, large enough that a proper $(d-1)$-coloring
		embeds $B$ in $K(m_1,\ldots,m_{d-1})$.
		Put $Q=A\vee K(m_1,\ldots,m_{d-1})$.
		For every $i\ge2$, the leaf inequality gives
		$(a-i)/d+(l_i-1)/2<(a-1)/d$.
		Thus the first index is the unique maximizing index
		in~\cite[Theorem 1.4]{SF}. Since $l_1=1$, that theorem
		gives $\Ext(n,Q)=\{H_a(n)\}$ for all sufficiently large $n$.
		
		Deleting fewer than $a$ vertices leaves an edge in $A$
		and leaves the chromatic number of $B$ equal to $d-1$.
		Hence $\sigma(F)\ge a$. Deleting the $a$ star centers
		gives the reverse inequality, so $\sigma(F)=a$.
		A copy of $F$ in $H_a(n)$ would become $d$-colorable after
		deleting the preimages of at most $a-1$ core vertices.
		This contradicts $\sigma(F)=a$, so $H_a(n)$ is $F$-free.
		Since $F\subseteq Q$,
		every $F$-free graph is also $Q$-free. Consequently,
		$e(H_a(n))\le\ex(n,F)\le\ex(n,Q)=e(H_a(n))$.
		Every extremal $F$-free graph is therefore extremal for $Q$,
		which proves the asserted uniqueness.
		
		The factors are nonempty, so their join is connected,
		and their chromatic numbers add to $d+1$.
		Classical stability~\cite{Furedi,Simonovits} implies that every
		$F$-free graph with $\ex(n,F)-o(n^2)$ edges can be
		transformed into $T_d(n)$ by $o(n^2)$ edge modifications. Since $H_a(n)$ differs
		from $T_d(n)$ by $O_F(n)$ edge modifications, this also
		proves stability with respect to $H_a(n)$.
	\end{proof}
	
	\begin{theorem}\label{thm:factor}
		Under the hypotheses of the preceding theorem, let $F=A\vee B$.
		If $d\ge3$, then
		\begin{equation}\label{eq:join-mu}
		\mu_d(F)=\min\{\sum_{i\in[a]} l_i,\ a+\sigma(B)-1,\ \mu_{d-2}(B)\}.
		\end{equation}
		For $d=2$, the graph $B$ is independent with $v(B)\ge a$, and
		$\mu_2(F)=\min\{\rho(A),a+v(B)-1\}$. For $d=3$,
		\eqref{eq:join-mu} becomes
		$\mu_3(F)=\min\{\rho(A),a+\tau(B)-1,\rho(B)\}$.
	\end{theorem}
	
	\begin{proof}
		First suppose $d\ge3$.
		Let $U$ be a set satisfying the condition in~\eqref{eq:mu}, and let
		$X=U\cap V(A)$ and $Y=U\cap V(B)$.
		Since chromatic numbers add under joins,
		$\chi(A-X)+\chi(B-Y)\le d-1$.
		If $A-X$ is empty, then $F[U]$ contains $A$ and has rank at
		least $\rho(A)=\sum_{i\in[a]} l_i$. This bound is attained by taking $U=V(A)$.
		
		If $A-X$ is nonempty and independent, $X$ covers $A$, so $|X|\ge a$.
		The chromatic inequality forces $\chi(B-Y)\le d-2$,
		and hence $|Y|\ge\sigma(B)$. Both $X$ and $Y$ are nonempty,
		so $F[U]=A[X]\vee B[Y]$ is connected. Its rank is therefore
		$|X|+|Y|-1\ge a+\sigma(B)-1$.
		Taking all star centers for $X$ and a minimum critical vertex
		set of $B$ for $Y$ attains this bound. The remaining graph is
		$(d-1)$-colorable, so this choice is feasible.
		
		If $A-X$ has an edge, it has chromatic number two, whence
		$\chi(B-Y)\le d-3$ and $\rho(F[U])\ge\rho(B[Y])\ge\mu_{d-2}(B)$.
		Taking $X=\varnothing$ and a minimizing $Y$ attains this bound:
		the remaining join has chromatic number at most $2+(d-3)=d-1$.
		These three cases prove~\eqref{eq:join-mu}.
		
		For $d=2$, the graph $B$ is independent and
		$v(B)=\sigma(B)\ge a$.
		The graph $F-U$ must be independent, so $A-X$ cannot
		contain an edge. If it is empty, the minimum possible rank is
		$\rho(A)$, obtained by $U=V(A)$.
		Otherwise all of $B$ must lie in $Y$
		and $X$ must cover $A$. The induced join then has rank at least
		$a+v(B)-1$, obtained by taking the star centers together with $V(B)$.
		Thus $\mu_2(F)=\min\{\rho(A),a+v(B)-1\}$.
		
		When $d=3$, the condition $\chi(B-Y)\le0$ requires $Y=V(B)$,
		so $\mu_1(B)=\rho(B)$. Also $\sigma(B)=\tau(B)$ for a bipartite
		graph with an edge. Substitution into~\eqref{eq:join-mu}
		completes the proof.
	\end{proof}

	\begin{proof}[Proof of Corollary~\ref{cor:near2}]
		Choose $a$ sufficiently large that
		$\varepsilon(1+a(a-1)/d)>a+1$.
		Let $l_1=1$ and $l_i=\lceil2(i-1)/d\rceil$ for $2\le i\le a$.
		These leaf counts satisfy the strict inequalities in
		Theorem~\ref{thm:factor}. Write $L=\sum_{i=1}^a l_i$.
		Then $L\ge1+a(a-1)/d$, so $\varepsilon L>a+1$.
		Take $B$ to be the disjoint union of $L$ copies of $K_{d-1}$.
		In particular, $B=I_L$ when $d=2$. We have $\sigma(B)=L\ge a$.
		If $d\ge3$, reducing $\chi(B)$ to at most $d-3$ requires
		deleting at least two vertices from each clique. The deleted
		vertices induce a graph of rank at least one in each clique.
		Choosing exactly two vertices per clique gives
		$\mu_{d-2}(B)=L$. The rank formula in Theorem~\ref{thm:factor}
		now gives $\mu_d(F)=L$. Its separate formula when $d=2$ gives
		the same value.
		
		The extremal result in Section~\ref{sec:joins} gives~\eqref{eq:E0}.
		By Lemma~\ref{lem:cost}, $c(n,F)=\Theta_F(n^{f-a-1})$.
		For sufficiently large $n$, $n^{2-\varepsilon}\le\eta_F n^2$.
		Theorem~\ref{thm:general} bounds the ratio $h_F(n,q)/c(n,F)$
		by $C_F n^{a+1-L}(1+q/n)^L$. For $1\le q\le n^{2-\varepsilon}$,
		we have $1+q/n\le2n^{1-\varepsilon}$.
		The ratio is therefore $O_F(n^{a+1-\varepsilon L})=o(1)$
		uniformly in $q$.
	\end{proof}
	
	\begin{proposition}\label{prop:leafopt}
		Let $a,d\ge2$ and let
		$L_d(a)=1+\sum_{i=2}^a\lceil2(i-1)/d\rceil$.
		Suppose $L_d(a)>a+1$. Among the joins in Theorem~\ref{thm:factor}
		with these $a,d$, the largest exponent $\beta$ supplied by the
		rank bound for $h_F(n,q)=o(c(n,F))$ in the range
		$1\le q=o(n^\beta)$ is $2-(a+1)/L_d(a)$.
		For $h_F(n,q)=o(q c(n,F))$ in the same form of range, the
		largest exponent is $2-(a-1)/(L_d(a)-1)$.
		Both exponents are attained by taking $l_1=1$,
		$l_i=\lceil2(i-1)/d\rceil$ for $i\ge2$, and
		$B=L_d(a)K_{d-1}$.
	\end{proposition}
	\begin{proof}
		The strict leaf inequality $l_i-1<2(i-1)/d$ is equivalent to
		$l_i\le\lceil2(i-1)/d\rceil$. Hence $\rho(A)\le L_d(a)$.
		In the definition of $\mu_d(F)$, the set $V(A)$ is feasible
		because $F-V(A)=B$ is $(d-1)$-colorable. Thus
		$\mu_d(F)\le\rho(A)\le L_d(a)$. The leaf counts in the
		statement give $\rho(A)=L_d(a)$. With the specified choice
		of $B$, the rank calculation in the proof of
		Corollary~\ref{cor:near2} gives $\mu_d(F)=L_d(a)$.
		
		Write $\mu=\mu_d(F)$. For the first comparison, the rank
		bound gives $h_F(n,q)/c(n,F)\le C_F n^{a+1-\mu}(1+q/n)^\mu$.
		Suppose $\mu>a+1$. The first ratio tends to zero for
		$1\le q=o(n^{2-(a+1)/\mu})$. For the second comparison,
		the two terms in~\eqref{eq:ratio} tend to zero uniformly
		from $q=1$ up to $q=o(n^{2-(a-1)/(\mu-1)})$.
		Both exponents increase with $\mu$. The largest attainable
		rank $L_d(a)$ therefore gives the stated exponents.
	\end{proof}
	
	\section{The rank condition and supersaturation thresholds}\label{sec:necessary}
	
	The constructions in Section~\ref{sec:joins} use large ranks
	to obtain $h_F(n,q)<t_F(n,q)$. We now consider the rank
	condition required for an unbounded initial interval of
	equality. Under~\eqref{eq:E0}, this forces $\mu_d(F)=a$.
	At this rank, we compare bounded, sublinear, linear, and
	superlinear thresholds and prove
	Theorem~\ref{thm:boundary-thresholds}.
	

	\begin{proposition}\label{prop:boundary}
		Under~\eqref{eq:E0}, $\mu_d(F)\ge a$. If $\mu_d(F)=a$, then every minimizing set $U$ in~\eqref{eq:mu} satisfies
		\begin{equation}\label{eq:boundary-cliques}
		F[U]=K_{b_1}\sqcup\cdots\sqcup K_{b_\ell},\qquad
		\sum_{i=1}^{\ell}(b_i-1)=a,
		\end{equation}
		where $\ell=\kappa(F[U])$ and each $b_i$ is a positive integer.
		The case $b_i=1$ allows isolated vertices. 
	\end{proposition}
	\begin{proof}
		Fix $U\subseteq V(F)$ with $\chi(F-U)\le d-1$.
		Let $X$ be a minimum vertex cover of $F[U]$.
		The set $U\setminus X$ is independent. A $(d-1)$-coloring of
		$F-U$, together with one new color for this set, gives
		$\chi(F-X)\le d$. Hence
		$a=\sigma(F)\le\tau(F[U])\le\rho(F[U]).$
		For the last inequality, choose all but one vertex in each
		connected component. Minimize over $U$ to obtain $\mu_d(F)\ge a$.
		Both parameters are integers, which proves the boundary alternative.
		
		If $U$ minimizes the rank and $\mu_d(F)=a$, equality holds
		throughout the preceding chain. Cover number and graphic rank
		are additive over components. For each connected component $J$
		of $F[U]$, equality gives
		$v(J)-\alpha(J)=v(J)-1$. Thus $\alpha(J)=1$, so $J$ is complete.
		This proves~\eqref{eq:boundary-cliques}.

	\end{proof}

	\begin{theorem}\label{thm:necessary}
		Under~\eqref{eq:E0}, if $Q_F(n)\to\infty$, then $\mu_d(F)=a$.
		Every minimizing set in~\eqref{eq:mu} induces the disjoint union of cliques
		in~\eqref{eq:boundary-cliques}.
	\end{theorem}
	\begin{proof}
		Proposition~\ref{prop:boundary} gives $\mu_d(F)\ge a$.
		If $\mu_d(F)\ge a+1$, Theorem~\ref{thm:ratio} gives failure
		at a fixed integer $q_0$. Eventually $Q_F(n)\ge q_0$, a
		contradiction. Apply Proposition~\ref{prop:boundary} again.
	\end{proof}
	
	Ma and Yuan's counterexample attains the boundary rank and
	has a bounded initial equality interval.
	
	\begin{proposition}
		\label{prop:boundary-negative}
		Fix $a\ge 3$. Let
		$F_0=aK_2\vee(P_4\sqcup (a-2)K_2).$
		Then $F_0$ satisfies~\eqref{eq:E0} with $d=3$ and
		$\mu_d(F_0)=a$. There are a constant $\delta>0$
		and a fixed positive integer $q_0$ such that
		$h_{F_0}(n,q)<q c(n,F_0)\le t_{F_0}(n,q)$ for $q_0\le q\le\delta n$ and 
		all sufficiently large $n$.
	\end{proposition}
	\begin{proof}
		The bipartite factor $P_4\sqcup(a-2)K_2$ has vertex-cover
		number $a$ and rank $a+1$. The extremal result in
		Section~\ref{sec:joins}
		gives~\eqref{eq:E0}. Theorem~\ref{thm:factor} gives
		$\mu_3(F_0)=\min\{a,2a-1,a+1\}=a$.
		The strict inequality is the $k=a$ instance of the construction
		of Ma and Yuan~\cite[Theorem 1.4 and Section 3]{MY}.
	\end{proof}

	
	We recall two parameters of Ma and Yuan~\cite[Section 6]{MY}.
	Let $F$ be color-$a$-critical with $\chi(F)=d+1$.
	Call an $a$-vertex set $X$ critical if $\chi(F-X)=d$.
	For each such $X$ and each proper $d$-coloring
	$V(F-X)=V_1\sqcup\cdots\sqcup V_d$, consider the numbers
	$|N_F(x)\cap V_i|$ for $x\in X$ and $i\in[d]$.
	The parameter $t(F)$ is the minimum of these numbers that
	are at least two, over all independent critical sets and
	all such colorings. The parameter $s(F)$ is the minimum
	of the positive numbers, over all nonindependent critical
	sets and all such colorings. Each minimum is $\infty$
	if the corresponding collection is empty.
	
	Fix $a\ge3$ and let
	$A=aK_2$ and $F=A\vee B$,
	where $B$ is formed from $a$ disjoint stars $K_{1,s_i}$,
	$s_i\ge2$, by adding a nonempty bipartite graph $R$ on their
	centers. Let $s=\min\{a,s_1,\ldots,s_a\}$.
	The centers form a vertex cover of $B$, and each of the $a$
	disjoint stars requires at least one vertex in a cover.
	Thus $\tau(B)=a$. The rank of $B$ is at least $a$ because
	it contains a matching of size $a$. The extremal result in
	Section~\ref{sec:joins} gives~\eqref{eq:E0}, and Theorem~\ref{thm:factor} gives
	$\mu_3(F)=a$.
	The edges of $A$ form an induced matching in $F$.
	Deleting $E(A)$ lowers the chromatic number, and
	$\sigma(F)=a$ by Lemma~\ref{lem:cost}. Hence $F$ is
	color-$a$-critical.
	
	A set of $a$ vertices whose deletion lowers $\chi(F)$ must
	cover the edges of one factor. In $A$, it takes one endpoint
	per matching edge. In $B$, it consists of all the centers.
	Sets of the first kind are independent, and the set of centers
	contains an edge of $R$. In Ma and Yuan's notation, $t(F)$ is therefore
	the smallest class size
	in a proper two-coloring of $B$. Each class meets every star.
	The endpoints of an edge between two centers lie in opposite
	classes, so each class contains all the leaves of one of
	these two stars. Thus $t(F)\ge a+1\ge4$.
	The nonindependent critical set consists of all star centers.
	After deleting it, each center has $a$ neighbors in each
	of the two classes of $A$, and $s_i$ neighbors in the leaf class.
	Hence $s(F)=\min\{a,s_1,\ldots,s_a\}=s\ge2$.
	
	\begin{corollary}[Ma and Yuan~{\cite[Theorem 6.1]{MY}}]
		\label{thm:matching-known}
		For the graph $F$ above, $Q_F(n)=\Theta_F(n^{1-1/s})$.
	\end{corollary}
	
	For any integer $s\ge2$, take $a\ge\max\{3,s\}$ and join
	$aK_2$ to the graph formed from $a$ copies of $K_{1,s}$
	by adding an edge between two centers. This gives
	$\mu_3(F)=\sigma(F)=a$ and realizes the exponent $1-1/s$.
	For instance, with $a=3$, the choices $s=2$ and $s=3$ give
	thresholds of orders $\sqrt n$ and $n^{2/3}$ at the same rank.
	
	We next give examples with $Q_F(n)=\Theta(n)$.
	For integers $s,t\ge2$, let $K^+_{s,t}$ be obtained from $K_{s,t}$ by adding
	an edge to the part of size $s$. Pikhurko and Yilma
	\cite[Theorem 4.9]{PY} show that $Q_{K^+_{s,2}}(n)=\omega(n)$
	for $s\in\{3,4,5\}$. We show that the interval becomes linear
	after taking two disjoint copies.
	
	\begin{theorem}\label{thm:double}
		Let $D$ be a connected color-critical graph with $\chi(D)=3$. Let 
		$F=D\sqcup D$.
		Then $F$ is stable and $\mu_2(F)=\sigma(F)=2$.
		For all sufficiently large $n$,
		$\Ext(n,F)=\{K_1\vee T_2(n-1)\}$.
		There are constants $\delta_D,\varepsilon_D>0$ such that
		$h_F(n,q)=t_F(n,q)$ for $1\le q\le\delta_Dn$, whereas
		\[
		h_F(n,\lfloor n/2\rfloor)
		\le(1-\varepsilon_D)t_F(n,\lfloor n/2\rfloor).
		\]
		In particular, $Q_F(n)=\Theta_D(n)$.
	\end{theorem}
	
	\begin{proof}
		Deleting one critical edge from each component makes $F$ bipartite.
		These two edges form an induced matching, since the
		components are disjoint.
		Deleting one vertex cannot make it bipartite, since the other
		component remains. Hence $F$ is color-$2$-critical.
		By~\cite[Theorem 2.9 and Lemma 2.10]{MY}, $F$ is stable
		and has the stated extremal graph. Also $\sigma(F)=2$.
		Take an edge of $D$ whose deletion makes $D$ bipartite.
		Its endpoints lie in the same part of the resulting bipartition,
		since $D$ is three-chromatic. Taking this part in both copies of
		$D$ gives a set of rank two with independent complement.
		Thus $\mu_2(F)\le2$. Proposition~\ref{prop:boundary} gives
		the reverse inequality.
		We check the conditions of~\cite[Definition 5.2]{MY}
		before applying their Theorem~5.5.
		For a partition $V(F)=X\sqcup V_1\sqcup V_2$, these
		conditions require a matching of size at least $2-|X|$
		in $F[V_1]\sqcup F[V_2]$. If $F[X]$ contains an edge,
		the required size is at least $3-|X|$.
		When $|X|\le1$, at least $2-|X|$ components of $F$
		are untouched. Each is three-chromatic and therefore
		contributes an edge to $F[V_1]\sqcup F[V_2]$.
		These edges are disjoint. If $|X|=2$ and $F[X]$ has
		an edge, then $X$ lies in one component, so the other
		component again contributes an internal edge.
		All remaining required bounds are nonpositive.
		Thus~\cite[Theorem 5.5]{MY} gives the equality for
		$q\le\delta_Dn$. This proves the asserted linear lower bound for $Q_F(n)$.
		
		It remains to prove the upper bound on the initial interval.
		Let $N=\lfloor n/2\rfloor$, $m=v(D)$, and let $k$ be the number
		of critical edges of $D$. Write $\alpha=2k/|\Aut(D)|$.
		Every critical edge lies on an odd cycle. Since $D$ is connected,
		deleting such an edge leaves a connected bipartite graph.
		Its endpoints lie in the same bipartition class.
		Moreover, every endpoint of a critical edge has degree at least
		three. A degree-one vertex lies on no cycle. If an endpoint had
		degree two, its other incident edge would belong to every odd
		cycle as well. That edge would also be critical, contrary to
		the matching assumption.

		Let $H=K_1\vee T_2(n-1)$, with core $z$ and principal classes
		of orders $N+O(1)$. Add any $N$ edges, and let $J$ be their graph.
		Consider first the copies of $D$ that avoid $z$ and use exactly
		one edge of $J$. For a prescribed new edge, its preimage must
		be a critical edge. There are $k$ choices and two orders for
		its endpoints. The remaining bipartition is then forced.
		Thus each new edge gives
		$\alpha N^{m-2}+O_D(N^{m-3})$ copies. These families are disjoint,
		so their union has size $\alpha N^{m-1}+O_D(N^{m-2})$.
		
		Next select copies of $D$ that contain $z$ and use no edge of $J$.
		Choose an endpoint $x$ of a critical edge $xy$ as the preimage
		of $z$. Use either orientation of the bipartition of $D-xy$
		on the other vertices. There are $2k$ possible endpoints and
		two orientations. No endpoint is counted twice, since the
		critical edges form a matching. These selected embeddings are
		invariant under automorphisms of $D$. They therefore give a
		family of size $2\alpha N^{m-1}+O_D(N^{m-2})$.
		Each fixed noncore vertex belongs to $O_D(N^{m-2})$ members
		of this family.
		
		Pair one member of each family, requiring them to be disjoint.
		Each noncore copy has $m$ vertices. The bound for a fixed
		noncore vertex shows that it meets only $O_D(N^{m-2})$
		members of the core family. There are $O_D(N^{m-1})$
		noncore copies, so intersecting pairs contribute
		$O_D(N^{2m-3})$.
		Since $D$ is connected, the two components of the chosen
		copy of $F$ uniquely determine the pair. Exactly one component
		contains $z$, so no factor of two occurs in this count.
		These copies contain $z$ and use exactly
		one new edge. Their number is at least
		$2\alpha^2N^{2m-2}-O_D(N^{2m-3})$.

		Suppose first that $\Delta(J)\le N/4$.
		The number of unordered pairs of disjoint edges of $J$ is
		\[
		\binom N2-\sum_x\binom{d_J(x)}2
		\ge\binom N2-N(\Delta(J)-1)\ge N^2/4.
		\]
		Each pair extends to
		$\alpha^2N^{2m-4}+O_D(N^{2m-5})$ disjoint pairs of $D$-copies,
		with one prescribed new edge in each copy.
		Their two new edges uniquely determine the original edge pair,
		so no further multiplicity arises. These $F$-copies avoid $z$.
		They supply an additional $\Omega_D(N^{2m-2})$ copies.
		
		Now suppose that a vertex $w$ has $d_J(w)>N/4$.
		Fix a critical edge $ab$ of $D$, and let $\ell=d_D(a)-1\ge2$.
		In the bipartition of $D-ab$, the vertices $a,b$ lie on the
		same side. Map $a$ to $w$. Map its $\ell$ neighbors other
		than $b$ to distinct new neighbors of $w$ in its principal class.
		Map the vertices on the side of $a$, other than $a$, to the
		opposite principal class. Map the other side to the class of
		$w$, with the specified neighbors already chosen.
		All required edges except those $\ell$ incident edges are crossing
		edges. This gives $\Omega_D(N^{m-1})$ copies of $D$ avoiding $z$,
		each using exactly $\ell$ new edges.
		Each has $2\alpha N^{m-1}+O_D(N^{m-2})$ disjoint partners
		in the selected core family.
		Dividing by at most $|\Aut(D)|$ in the first count only changes
		a fixed constant. Hence these pairs supply
		$\Omega_D(N^{2m-2})$ further $F$-copies. They use at least
		two new edges, so they are disjoint from the earlier family.
		
		Both cases are uniform over the added graph $J$.
		Consequently, some $\eta_D>0$ satisfies
		\begin{equation}\label{eq:restricted-gap}
		t_F(n,N)\ge(2\alpha^2+\eta_D)N^{2m-2}
		-O_D(N^{2m-3}).
		\end{equation}

		Start instead with $T_2(n)$. Its deficit from $\ex(n,F)$ is
		$N-1$ for even $n$ and $N$ for odd $n$.
		We therefore add $2N-1$ or $2N$ internal edges, respectively,
		to obtain $\ex(n,F)+N$ edges.
		These edges can have maximum degree at most four: take the
		square of a cycle on a class of order $N$, deleting one edge
		when necessary. In the square, two vertices are adjacent
		when their distance on the cycle is at most two.
		
		The copies of $D$ using exactly one internal edge number
		$2\alpha N^{m-1}+O_D(N^{m-2})$.
		All other copies number $O_D(N^{m-2})$.
		Indeed, fix the two host classes of their source vertices.
		At least two internal edges give at least two edges in a spanning
		forest of the internal source graphs. Choose one root image per
		component. Each remaining image has at most four choices,
		because the internal maximum degree is at most four.
		There are only finitely many source partitions.
		Thus the graph contains $2\alpha N^{m-1}+O_D(N^{m-2})$ copies of $D$.
		The number of copies of $F$ is at most half the square of this quantity.
		It follows that
		$h_F(n,N)\le2\alpha^2N^{2m-2}+O_D(N^{2m-3})$.
		Comparison with~\eqref{eq:restricted-gap} gives the fixed
		relative gap in the statement. Together with Ma and Yuan's linear lower
		bound, this proves $Q_F(n)=\Theta_D(n)$.
	\end{proof}
	
	\begin{corollary}\label{cor:complete-bipartite}
		Let $s,t\ge2$, and let $D=K_{s,t}^+$. Then $Q_{2D}(n)=\Theta_{s,t}(n)$.
	\end{corollary}
	\begin{proof}
		The added edge is critical. The triangles through that edge
		show that no other edge is critical, since $t\ge2$.
		Apply Theorem~\ref{thm:double}.
	\end{proof}

	For $K^+_{s,2}$, deleting one endpoint of the added edge lowers the
	chromatic number. The part of order $s$ has
	rank one and its complement is independent. Rank zero would
	give a proper two-coloring. Thus
	$\mu_2(K^+_{s,2})=\sigma(K^+_{s,2})=1$.
	The graph is stable by the extremal theorem for color-critical
	graphs and classical stability~\cite{Furedi,Simonovits}.
	
	\begin{proof}[Proof of Theorem~\ref{thm:boundary-thresholds}]
		For part~\textup{(i)}, Proposition~\ref{prop:boundary-negative}
		gives $\mu_3(F_0)=\sigma(F_0)=a$ for every $a\ge3$.
		Its strict comparison at a fixed excess $q_0$ gives
		$Q_{F_0}(n)<q_0$ for all sufficiently large $n$.
		For part~\textup{(ii)}, take $a\ge\max\{3,s\}$ and
		$s_i=s$ for every $i$ in the construction of
		Corollary~\ref{thm:matching-known}.
		
		For part~\textup{(iii)}, take $F=2K^+_{s,t}$ with $s,t\ge2$.
		Theorem~\ref{thm:double} gives stability and
		$\mu_2(F)=\sigma(F)=2$. Corollary~\ref{cor:complete-bipartite}
		gives $Q_F(n)=\Theta_{s,t}(n)$.
		For part~\textup{(iv)}, take $F=K^+_{s,2}$ with
		$s\in\{3,4,5\}$. The rank and stability were checked above.
		Pikhurko and Yilma~\cite[Theorem 4.9]{PY} give
		$Q_F(n)=\omega(n)$.
		
		Parts~\textup{(i)}, \textup{(iii)}, and \textup{(iv)}
		realize $a\ge3$, $a=2$, and $a=1$, respectively.
	\end{proof}
	
	Table~\ref{tab:thresholds} records the examples and the
	sources of their thresholds.
	
	\begin{table}[htbp]
		\centering\small
		\caption{Orders of $Q_F(n)$ for stable graphs with $\chi(F)=d+1$ and
			$\mu_d(F)=\sigma(F)=a$.}
		\label{tab:thresholds}
		\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.27\textwidth}
				>{\centering\arraybackslash}p{.13\textwidth}
				>{\raggedright\arraybackslash}p{.17\textwidth}
				>{\raggedright\arraybackslash}p{.35\textwidth}@{}}
			\toprule
			Graph or family & $a$ & Order of $Q_F(n)$ & Source of the threshold \\
			\midrule
			$F_0$ in Proposition~\ref{prop:boundary-negative}
			& $\ge3$ & $O_F(1)$ & Ma and Yuan~\cite[Theorem 1.4]{MY} \\
			Family in Corollary~\ref{thm:matching-known}
			& $\ge\max\{3,s\}$ & $\Theta_F(n^{1-1/s})$ & Ma and Yuan~\cite[Theorem 6.1]{MY} \\
			$2K^+_{s,t}$, $s,t\ge2$
			& $2$ & $\Theta_{s,t}(n)$ & Theorem~\ref{thm:double}
			\\
			$K^+_{s,2}$, $s=3,4,5$
			& $1$ & $\omega(n)$ & Pikhurko and Yilma~\cite[Theorem 4.9]{PY} \\
			\bottomrule
		\end{tabular}
	\end{table}

	\section*{Data availability statement}
	
	No datasets were generated or analyzed in this study.
	
		\section*{Acknowledgments}
	This work is supported by NSFC (12671401).

\end{document}